\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\bH}{\mathbb H}
\newcommand{\bO}{\mathbb O}
\newcommand{\F}{\mathbb F}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fk}{\mathfrak k}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fu}{\mathfrak u}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\ad}{ad}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{The DDVV inequality on symmetric spaces}
\author{Mingzhi Guo}

\DeclareRobustCommand{\S}{\ensuremath{\mathsection}}

\begin{document}

\begin{abstract}
The DDVV inequality, formerly the normal scalar curvature conjecture, states that real symmetric matrices satisfy $\sum_{r,s}\norm{[B_r,B_s]}^2\le(\sum_r\norm{B_r}^2)^2$. We show that it is one case of a sharp inequality that holds on every irreducible symmetric space $M$ of compact type. Let $\kappa$ be the maximum of the sectional curvature and let $d$ be the dimension of the Helgason spheres of $M$. Then
\[
  \sum_{r,s=1}^p\ip{R(x_r,x_s)x_s}{x_r}\le\kappa\Bigl(1-\frac1{\min\{p,d\}}\Bigr)\Bigl(\sum_{r=1}^p\abs{x_r}^2\Bigr)^2
\]
for all tangent vectors $x_1,\dots,x_p$ at a point. Equality holds if and only if, after an orthogonal change of the tuple, $\min\{p,d\}$ of the vectors are orthogonal, of equal length and tangent to a Helgason sphere, and the others vanish. The proof is short and combines a scaling argument of Lu with an elementary estimate for restricted roots. It gives a uniform treatment of the known inequalities of this type for symmetric, skew-symmetric, Hermitian, skew-Hermitian and arbitrary matrices, with their optimal constants, and it yields new ones, for instance for quaternionic Hermitian matrices and for the exceptional Lie algebras $F_4$, $E_6$, $E_7$ and $E_8$. As applications we prove a pointwise inequality between the curvature, the normal curvature and the second fundamental form of a submanifold of a space form, and a sharp gap theorem for harmonic maps into compact symmetric spaces.
\end{abstract}

\maketitle

\section*{Status of this preprint}
The results, the proofs and the text of this manuscript were produced by the AI system Claude (Anthropic, model Claude Opus 5.6) at the request of the contributor. \textbf{The contributor has not verified the mathematics, and no mathematician has checked it so far.} A separate instance of the same AI system read the manuscript twice as a referee; it found no error in the proofs, and its corrections to other parts of the text have been incorporated. The inequalities, the constants and the cases of equality were tested numerically. These checks do not replace a verification by an expert. The literature was searched up to 29 December 2026 without finding the main theorem, but earlier work may have been missed. Corrections and comments are welcome.

\section{Introduction}

\subsection{Background}
Let $\norm\cdot$ be the Frobenius norm and $[X,Y]=XY-YX$. The DDVV inequality states that
\begin{equation}\label{DDVV}
  \sum_{r,s=1}^p\norm{[B_r,B_s]}^2\le\Bigl(\sum_{r=1}^p\norm{B_r}^2\Bigr)^2
\end{equation}
for all real symmetric $n\times n$ matrices $B_1,\dots,B_p$. It is the algebraic form \cite{DFV} of the normal scalar curvature conjecture of De Smet, Dillen, Verstraelen and Vrancken \cite{DDVV}, and it was proved by Lu \cite{Lu} and by Ge and Tang \cite{GT}. Later, the best constant $c$ for $p\ge3$ in
\begin{equation}\label{c}
  \sum_{r,s=1}^p\norm{[B_r,B_s]}^2\le c\,\Bigl(\sum_{r=1}^p\norm{B_r}^2\Bigr)^2
\end{equation}
was found for other classes of matrices: by Ge \cite{Ge} for real skew-symmetric matrices, by Ge, Xu, You and Zhou \cite{GXYZ} for Hermitian and skew-Hermitian matrices, and by Ge, Li and Zhou \cite{GLZ} for arbitrary real, complex and quaternionic matrices. The survey \cite{GLTZ} collects these results and asks for further inequalities of this type for matrices and Lie algebras \cite[Question~4.2]{GLTZ}.

In this paper we show that there is one sharp inequality behind these results. It holds on every symmetric space of compact type, and its proof takes only a few pages.

\subsection{The main result}
Let $M$ be a Riemannian symmetric space of compact type which is irreducible, that is, whose universal covering is not a product. The sign of the curvature tensor $R$ is chosen such that $\ip{R(x,y)y}x$ is the sectional curvature of the plane spanned by orthonormal vectors $x,y$. Let $\kappa>0$ be the maximum of the sectional curvature of $M$. Helgason \cite{He1} proved that $M$ contains totally geodesic submanifolds of constant curvature $\kappa$, that those of maximal dimension are conjugate under isometries of $M$, and that they are spheres unless $M$ is a real projective space; see also \cite[Ch.~VII, \S11]{He2}. We call the submanifolds of maximal dimension the \emph{Helgason spheres} of $M$, also if $M$ is a real projective space, and we denote their dimension by $d$. They are extremal in several respects; for instance, L\^e proved that they minimize the volume in their homology class if $M$ is simply connected \cite[Theorem~3.6]{Le}. We have
\[
  d=m+1,
\]
where $m$ is the multiplicity of the highest restricted root of $M$. The numbers $\kappa$ and $d$ do not change if $M$ is replaced by its universal covering. For simply connected $M$ the classification \cite[Ch.~X, Table~VI]{He2} gives $d=n$ for $S^n$, $d=3$ for compact simple Lie groups, $d=5$ for $SU(2n)/Sp(n)$, $d=4$ for $Sp(a+b)/Sp(a)\times Sp(b)$, $d=9$ for $E_6/F_4$, $d=8$ for $F_4/Spin(9)$, and $d=2$ in all other cases, see also \cite[\S3]{Le}.

\begin{theorem}\label{thm:main}
Let $M$ be an irreducible symmetric space of compact type, and let $\kappa$ and $d$ be as above. Let $p\ge2$, let $x_1,\dots,x_p$ be tangent vectors of $M$ at a point, and put $q=\min\{p,d\}$. Then
\begin{equation}\label{main}
  \sum_{r,s=1}^p\ip{R(x_r,x_s)x_s}{x_r}\le\kappa\Bigl(1-\frac1q\Bigr)\Bigl(\sum_{r=1}^p\abs{x_r}^2\Bigr)^2 .
\end{equation}
If the $x_r$ are not all zero, then equality holds if and only if there is $A\in O(p)$ such that the vectors $x_r'=\sum_sA_{rs}x_s$ have the following properties: $x_r'=0$ for $r>q$, and $x_1',\dots,x_q'$ are pairwise orthogonal, of the same length, and tangent to a Helgason sphere.
\end{theorem}

On an arbitrary Riemannian manifold $M$ with sectional curvature at most $\kappa$, $\kappa\ge0$, the left-hand side of \eqref{main} is at most
\begin{equation}\label{trivial}
  \kappa\sum_{r,s}\bigl(\abs{x_r}^2\abs{x_s}^2-\ip{x_r}{x_s}^2\bigr)\le\kappa\Bigl(1-\frac1{\min\{p,\dim M\}}\Bigr)\Bigl(\sum_r\abs{x_r}^2\Bigr)^2 ,
\end{equation}
because the rank of the Gram matrix of $x_1,\dots,x_p$ is at most $\min\{p,\dim M\}$. So the point of Theorem~\ref{thm:main} is that on a symmetric space $\dim M$ can be replaced by $d$: more vectors than fit into a Helgason sphere do not help. For $p\le d$ the inequality itself follows from \eqref{trivial}; for compact Lie groups and $p=3$ it was used in this way by Gursky, Kelleher and Streets in Yang--Mills theory \cite[Lemma~2.6]{GKS}.

Write $M=U/K$ with $\fu=\fk\oplus\fp$ and $T_oM=\fp$, and let $\fu$ carry the invariant inner product that induces the metric of $M$. As $\ip{R(x,y)y}x=\abs{[x,y]}^2$ on $\fp$, inequality \eqref{main} reads
\begin{equation}\label{alg}
  \sum_{r,s=1}^p\abs{[x_r,x_s]}^2\le\kappa\Bigl(1-\frac1q\Bigr)\Bigl(\sum_{r=1}^p\abs{x_r}^2\Bigr)^2\qquad(x_1,\dots,x_p\in\fp).
\end{equation}
In this form it holds for the noncompact dual of $M$ as well, because passing to the dual replaces $\fp$ by $i\fp$ and does not change the norms in \eqref{alg}. For $SL(n,\R)/SO(n)$ the space $\fp$ consists of the traceless symmetric matrices, $\kappa=2$ and $d=2$, and \eqref{alg} is \eqref{DDVV}. Table~\ref{tab} in Section~\ref{sec:matrices} lists the inequalities for the classical matrix spaces. For $\F=\R,\C,\bH$ the best constant in \eqref{c} for Hermitian $n\times n$ matrices over $\F$, $n\ge2$, is
\begin{equation}\label{herm}
  c=2\Bigl(1-\frac1{1+\dim_\R\F}\Bigr)=1,\ \frac43,\ \frac85\qquad(p\ge1+\dim_\R\F).
\end{equation}
The value $\frac85$ seems to be new for $n\ge3$; for $n=2$ it is contained in \cite[Theorem~4.3]{GLZ}. For $3\times3$ Hermitian matrices over the octonions one has to replace $\norm{[X,Y]}^2$ by an expression in the Jordan product, see \S\ref{ssec:table}, and then the constant is $\frac{16}9$. For two matrices over $\bH$ or $\bO$ these inequalities are due to Fox \cite[Theorem~6.3 and \S7]{Fox2}.

Theorem~\ref{thm:main} also applies to compact Lie groups. So it gives the optimal constants for all simple Lie algebras; inequalities of this type for Lie algebras were asked for in \cite[\S1]{GLZ} and \cite[Question~4.2]{GLTZ}. The case $p=2$ is due to Fox, see \cite[Theorem~1.1 and Remark~5.5]{Fox}. For $p\ge3$ the constants for the classical Lie algebras are known from \cite{Ge,GXYZ,GLZ}, and the one for $G_2$ follows from the case of $\mathfrak{so}(7,\C)$, while those for $F_4$, $E_6$, $E_7$ and $E_8$ seem to be new.

\begin{corollary}\label{cor:lie}
Let $\fg$ be a complex simple Lie algebra with dual Coxeter number $h^\vee$, Killing form $B$ and compact conjugation $\tau$, and let $\norm x^2=-B(x,\tau x)$. For all $p\ge3$ and $x_1,\dots,x_p\in\fg$,
\[
  \sum_{r,s=1}^p\norm{[x_r,x_s]}^2\le\frac2{3h^\vee}\Bigl(\sum_{r=1}^p\norm{x_r}^2\Bigr)^2 ,
\]
and the constant is optimal, also if all $x_r$ are taken from the compact real form.
\end{corollary}

\subsection{The eigenvalue estimate}
The main ingredient of the proof is an upper bound for sums of sectional curvatures, that is, for the upper intermediate Ricci curvatures in the terminology of \cite{LMP}. (For which $k$ the sums of $k$ such curvatures are positive on a symmetric space is studied in \cite{AQZ,LiuX2}.)

\begin{theorem}\label{thm:ricci}
Let $M$, $\kappa$ and $d$ be as in Theorem~\ref{thm:main}, and let $x,y_1,\dots,y_k$ be orthonormal tangent vectors of $M$ at a point. Then the sectional curvatures $K(x,y_i)$ satisfy
\[
  \sum_{i=1}^kK(x,y_i)\le\kappa\,\min\Bigl\{k,\frac{k+d-1}2\Bigr\}.
\]
\end{theorem}

For $SL(n,\R)/SO(n)$ this is Lu's inequality for real symmetric matrices \cite{Lu}, see \cite[Theorem~3.11]{GLTZ}, which is the key step in Lu's proof of \eqref{DDVV}. Ge, Li, Lu and Zhou extended it to normal matrices \cite[Corollary~5.3]{GLLZ}, and it is a special case of a conjecture of Lu and Wenzel \cite{LW} on arbitrary matrices. We deduce Theorem~\ref{thm:main} from Theorem~\ref{thm:ricci} by the scaling argument that Lu used in the case of symmetric matrices.

\subsection{Submanifolds}
The DDVV inequality comes from submanifold geometry. Let $N$ be a submanifold of a space form of curvature $\bar c$, with second fundamental form $h$, curvature tensor $R^N$ and normal curvature tensor $R^\perp$. Let
\[
  \widehat R(x,y)z=R^N(x,y)z-\bar c\,\bigl(\ip yzx-\ip xzy\bigr)
\]
be the part of the curvature that comes from $h$ in the Gauss equation. The squared norm of a tensor is the sum of the squares of all its components. Applied to the shape operators, \eqref{DDVV} says that $\abs{R^\perp}\le\abs h^2$. From Theorem~\ref{thm:main} for real Grassmannians we obtain an inequality that contains the intrinsic curvature as well.

\begin{corollary}\label{cor:sub}
At every point of $N$,
\[
  \abs{\widehat R}^2+\abs{R^\perp}^2\le2\,\abs h^4 .
\]
If $h\ne0$ at the point, then equality holds if and only if there are orthonormal tangent vectors $e_1,e_2$, orthonormal normal vectors $\nu_1,\nu_2$ and $\mu>0$ such that $h(e_1,e_1)=-h(e_2,e_2)=\mu\nu_1$, $h(e_1,e_2)=\mu\nu_2$, and $h(x,\cdot)=0$ for all $x$ orthogonal to $e_1$ and $e_2$.
\end{corollary}

\subsection{Harmonic maps}
The left-hand side of \eqref{main} is the curvature term of the target in the Bochner formula for harmonic maps. This leads to the following result.

\begin{theorem}\label{thm:harmonic}
Let $(X,g)$ be a closed connected Riemannian manifold with $\Ric\ge\varrho g$ for a constant $\varrho>0$, let $M$, $\kappa$ and $d$ be as in Theorem~\ref{thm:main}, and let $q=\min\{\dim X,d\}$. Let $f\colon X\to M$ be a harmonic map with
\begin{equation}\label{gap}
  \abs{df}^2\le\frac q{q-1}\cdot\frac\varrho\kappa
\end{equation}
on $X$. Then either $f$ is constant, or equality holds in \eqref{gap} everywhere and $f$ is totally geodesic. In the second case the universal covering of $X$ is a Riemannian product $S\times X'$, where $S$ is a round $q$-sphere of curvature $\varrho/(q-1)$ and $X'$ may be a point, and the lift of $f$ is the projection to $S$ followed by a homothetic immersion of $S$ onto a totally geodesic $q$-dimensional submanifold of a Helgason sphere of $M$.
\end{theorem}

Note that $\dim X\ge2$, because $\Ric>0$. If one uses only that the sectional curvature of the target is at most $\kappa$, that is \eqref{trivial}, the same argument gives the corresponding statement with $q=\min\{\dim X,\dim M\}$. With $q=\dim X$ this is due to Sealey \cite{Se}; see also Yano and Ishihara \cite{YI} and, for a recent version with the case of equality, Stepanov \cite{St}. For maps into Grassmannians, Chen and Zhou \cite{CZ} consider a gap condition of a different kind, in terms of the eigenvalues of the Laplacian of $X$. If $\dim X\ge d$, then the bound \eqref{gap} depends neither on $\dim X$ nor on $\dim M$. For example, it is $2\varrho/\kappa$ if $M$ is a complex Grassmannian or $SU(n)/SO(n)$, and it is $\frac32\varrho/\kappa$ if $M$ is a compact simple Lie group and $\dim X\ge3$.

\subsection*{Outline}
Section~\ref{sec:jacobi} contains the estimate for restricted roots and the proof of Theorem~\ref{thm:ricci}. Theorem~\ref{thm:main} is proved in Section~\ref{sec:proof}. Section~\ref{sec:matrices} contains the matrix inequalities and the proofs of Corollaries~\ref{cor:lie} and~\ref{cor:sub}, and Section~\ref{sec:harmonic} the proof of Theorem~\ref{thm:harmonic}.

\section{Jacobi operators and restricted roots}\label{sec:jacobi}

\subsection{Notation}
Let $M=U/K$ be as in Theorem~\ref{thm:main}, with $U$ compact and semisimple, let $\fu=\fk\oplus\fp$ be the corresponding decomposition, and identify $\fp$ with the tangent space of $M$ at the base point $o$. Since $M$ is irreducible, its metric is induced by an $\ad(\fu)$-invariant inner product $\ip\cdot\cdot$ on $\fu$. We have $[\fp,\fp]\subseteq\fk$, $R(x,y)z=-[[x,y],z]$ and $\ip{R(x,y)y}x=\abs{[x,y]}^2$ for $x,y,z\in\fp$. For $x\in\fp$ let
\[
  R_x\colon\fp\to\fp,\qquad R_xy=-[x,[x,y]],\qquad\ip{R_xy}y=\abs{[x,y]}^2 ,
\]
be the Jacobi operator. It is symmetric and positive semidefinite, and $R_xx=0$.

Let $\fa\subseteq\fp$ be a maximal abelian subspace, and for $\lambda\in\fa^*$ let $\fp_\lambda=\{y\in\fp:R_hy=\lambda(h)^2y\text{ for all }h\in\fa\}$. Let $\Sigma$ be the set of restricted roots, that is, of all $\lambda\ne0$ with $\fp_\lambda\ne0$. We use the following standard facts, see \cite[Ch.~VII and X]{He2} and, for reduced root systems, \cite[\S\S9--10]{Hu}. The only irreducible nonreduced root systems are those of type $BC_r$, with the roots $\pm e_i$, $\pm2e_i$ and $\pm e_i\pm e_j$, $i\ne j$; the longest roots are $\pm2e_i$, and (ii) and (iii) are obvious in this case.

\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Every element of $\fp$ is conjugate under $K$ to an element of $\fa$. With respect to the inner product induced on $\fa^*$, the set $\Sigma$ is an irreducible, possibly nonreduced root system, and $\fp=\fa\oplus\bigoplus_{\lambda\in\Sigma^+}\fp_\lambda$ for every choice of positive roots. We write $m_\lambda=\dim\fp_\lambda$.
\item The squared lengths of two roots of $\Sigma$ have a ratio in $\{1,2,3,4\}$ or its inverse. The roots of maximal length form one orbit of the Weyl group. As Weyl group elements are induced by elements of $K$, all these roots have the same multiplicity $m$. We call them the \emph{long} roots. The highest root is long.
\item If $\lambda$ is long and $\mu\ne\pm\lambda$ is a root, then $2\ip\lambda\mu/\abs\lambda^2\in\{0,\pm1\}$.
\item For a long root $\lambda$ let $h_\lambda\in\fa$ be the vector with $\lambda(h)=\ip{h_\lambda}h$. Then $\R h_\lambda\oplus\fp_\lambda$ is the tangent space of a Helgason sphere, and all tangent spaces of Helgason spheres at $o$ are conjugate to it under $K$. In particular $d=m+1$.
\end{enumerate}

For a unit vector $h\in\fa$ the eigenvalues of $R_h$ are $0$ on $\fa$ and $\lambda(h)^2$ on $\fp_\lambda$. Hence
\begin{equation}\label{kappa}
  \kappa=\max_{\lambda\in\Sigma}\max_{\abs h=1}\lambda(h)^2=\max_{\lambda\in\Sigma}\abs\lambda^2 ,
\end{equation}
so that $\abs\lambda^2=\kappa$ for long roots and, by (ii), $\abs\lambda^2\le\kappa/2$ for all other roots.

\subsection{The estimate}

\begin{proposition}\label{prop:roots}
Let $x\in\fp$ be a unit vector, let $\rho_1\ge\rho_2\ge\cdots\ge0$ be the eigenvalues of $R_x$, and put $\rho_i=0$ for $i>\dim\fp$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\displaystyle\sum_i\Bigl(\rho_i-\frac\kappa2\Bigr)_+\le\frac{\kappa m}2$.
\item $\displaystyle\sum_{i=1}^k\rho_i\le\kappa\,\min\Bigl\{k,\frac{k+m}2\Bigr\}$ for all $k\ge1$.
\item Let $\rho_1=\kappa$. Then the eigenspace $E$ of $R_x$ for the eigenvalue $\kappa$ has dimension $m$, $\R x\oplus E$ is the tangent space of a Helgason sphere, and all other eigenvalues of $R_x$ are at most $\kappa/4$.
\item If equality holds in \textup{(a)}, then $\rho_1=\kappa$ or $\rho_1\le\frac34\kappa$, and there is a long root $\lambda$ with $\lambda(h)^2>\kappa/2$, where $h\in\fa$ is conjugate to $x$ under $K$.
\end{enumerate}
\end{proposition}

\begin{proof}
By (i) we may assume that $x=h\in\fa$. Let
\[
  \mathcal E=\Bigl\{\lambda\in\Sigma^+:\ \lambda(h)^2>\frac\kappa2\Bigr\},\qquad e=\abs{\mathcal E}.
\]
If $\lambda\in\mathcal E$, then $\abs\lambda^2\ge\lambda(h)^2>\kappa/2$, so $\lambda$ is long and $m_\lambda=m$.

(a) If $e=0$, the left-hand side is zero. Let $e\ge1$. The Gram matrix $G=(\ip\lambda\mu)_{\lambda,\mu\in\mathcal E}$ has diagonal entries $\kappa$, and by (iii) its other entries have absolute value at most $\kappa/2$. Therefore its largest eigenvalue is at most $\kappa+(e-1)\frac\kappa2=(e+1)\frac\kappa2$. The matrix $G$ equals $V^TV$ for the linear map $V\colon\R^{\mathcal E}\to\fa$, $V(c)=\sum_\lambda c_\lambda h_\lambda$. Hence
\begin{equation}\label{gram}
  \sum_{\lambda\in\mathcal E}\lambda(h)^2=\abs{V^Th}^2\le(e+1)\frac\kappa2 ,
\end{equation}
and
\[
  \sum_i\Bigl(\rho_i-\frac\kappa2\Bigr)_+=m\sum_{\lambda\in\mathcal E}\Bigl(\lambda(h)^2-\frac\kappa2\Bigr)\le m\Bigl((e+1)\frac\kappa2-e\,\frac\kappa2\Bigr)=\frac{\kappa m}2 .
\]

(b) By \eqref{kappa}, $\rho_i\le\kappa$ for all $i$, and by (a), $\sum_{i=1}^k\rho_i\le k\frac\kappa2+\frac{\kappa m}2$.

(c) There is $\lambda\in\Sigma^+$ with $\kappa=\lambda(h)^2=\ip{h_\lambda}h^2\le\abs\lambda^2\le\kappa$. So $\lambda$ is long and $h=\pm h_\lambda/\sqrt\kappa$. For $\mu\in\Sigma^+$, $\mu\ne\lambda$, (iii) gives $\mu(h)^2=\ip\mu\lambda^2/\kappa\le\kappa/4$. Therefore $E=\fp_\lambda$, and the assertion follows from (iv).

(d) Equality in (a) requires $e\ge1$ and equality in \eqref{gram}. So $h$ is an eigenvector of $VV^T$ for the largest eigenvalue $(e+1)\frac\kappa2$, and $V^Th=(\lambda(h))_{\lambda\in\mathcal E}$ is an eigenvector of $G$ for the same eigenvalue. Let $\lambda\in\mathcal E$ be such that $\abs{\lambda(h)}$ is maximal. Then
\[
  (e+1)\frac\kappa2\abs{\lambda(h)}=\Bigl|\sum_{\mu\in\mathcal E}\ip\lambda\mu\,\mu(h)\Bigr|\le\kappa\abs{\lambda(h)}+\frac\kappa2\sum_{\mu\in\mathcal E,\,\mu\ne\lambda}\abs{\mu(h)}\le(e+1)\frac\kappa2\abs{\lambda(h)} .
\]
So all $\abs{\mu(h)}$, $\mu\in\mathcal E$, are equal, and \eqref{gram} gives $\rho_1=\lambda(h)^2=\frac{e+1}{2e}\kappa$. This is $\kappa$ for $e=1$ and at most $\frac34\kappa$ for $e\ge2$.
\end{proof}

For $SL(n,\R)/SO(n)$, where $m=1$ and the roots form a system of type $A$, part (a) is contained in Lu's lemma \cite[\S3]{Lu}, see also \cite[Lemma~5.2]{GLLZ}.

\begin{proof}[Proof of Theorem~\ref{thm:ricci}]
We may assume that the point is $o$. Then $K(x,y_i)=\ip{R_xy_i}{y_i}$, and by Ky Fan's maximum principle $\sum_{i=1}^k\ip{R_xy_i}{y_i}\le\sum_{i=1}^k\rho_i$. As $m=d-1$, the claim is Proposition~\ref{prop:roots}(b).
\end{proof}

The bound of Theorem~\ref{thm:ricci} is attained for $k\le m$ by vectors tangent to a Helgason sphere. It is also attained for $k=em$ if $\Sigma$ contains $e$ long roots $\lambda_1,\dots,\lambda_e$ with $\ip{\lambda_i}{\lambda_j}=\kappa/2$ for $i\ne j$: let $x$ be the unit vector in the direction of $\sum_ih_{\lambda_i}$, and let the $y_i$ form an orthonormal basis of $\bigoplus_i\fp_{\lambda_i}$. Then $\lambda_i(x)^2=\frac{e+1}{2e}\kappa$ for all $i$, and the sum of the curvatures is $\frac{(e+1)m}2\kappa$.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

For $x=(x_1,\dots,x_p)\in\fp^p$ put $\abs x^2=\sum_r\abs{x_r}^2$ and $N(x)=\sum_{r,s}\abs{[x_r,x_s]}^2$. The group $O(p)$ acts on $\fp^p$ by $(Ax)_r=\sum_sA_{rs}x_s$. Since $[(Ax)_r,(Ax)_s]=\sum_{a,b}A_{ra}A_{sb}[x_a,x_b]$ and $A\otimes A$ is orthogonal, $N(Ax)=N(x)$ and $\abs{Ax}=\abs x$. We have to show that
\[
  c:=\max_{\abs x=1}N(x)
\]
is equal to $\kappa(1-\frac1q)$, and to determine the maximizers. If $x_1,\dots,x_q$ are orthogonal vectors of length $q^{-1/2}$ tangent to a Helgason sphere and $x_r=0$ for $r>q$, then $N(x)=\kappa\,q(q-1)/q^2$. So $c\ge\kappa(1-\frac1q)$, and tuples $x$ of the form described in the theorem attain this value.

\subsection{Maximizers}\label{ssec:max}
Let $x$ be a maximizer. After applying an element of $O(p)$ that diagonalizes the Gram matrix of $x_1,\dots,x_p$ we may assume that the $x_r$ are pairwise orthogonal and that the numbers $t_r=\abs{x_r}^2$ satisfy $t_1\ge\dots\ge t_p\ge0$, $\sum_rt_r=1$. For $\varepsilon\in\R$ the tuple $x(\varepsilon)=((1+\varepsilon)x_1,x_2,\dots,x_p)$ satisfies $c\,\abs{x(\varepsilon)}^4-N(x(\varepsilon))\ge0$, with equality for $\varepsilon=0$. The derivative at $\varepsilon=0$ is $4ct_1-4\sum_{s\ge2}\abs{[x_1,x_s]}^2$, and so
\begin{equation}\label{stat}
  \sum_{s=2}^p\abs{[x_1,x_s]}^2=c\,t_1 .
\end{equation}
Let $u=x_1/\abs{x_1}$. For $s\ge2$ put $\theta_s=\ip{R_uu_s}{u_s}$ with $u_s=x_s/\abs{x_s}$ if $t_s>0$, and $\theta_s=0$ if $t_s=0$. Then \eqref{stat} becomes $c=\sum_{s\ge2}t_s\theta_s$. Let
\[
  w_1=\dots=w_m=\kappa,\qquad w_i=\frac\kappa2\ \ (i>m),\qquad W_j=\sum_{i=1}^jw_i=\kappa\,\min\Bigl\{j,\frac{j+m}2\Bigr\}.
\]
The vectors $u_s$ with $t_s>0$ are orthonormal, so Ky Fan's maximum principle and Proposition~\ref{prop:roots}(b) give $\Theta_j:=\sum_{s=2}^{j+1}\theta_s\le W_j$ for $1\le j\le p-1$. With $t_{p+1}:=0$, summation by parts yields
\begin{equation}\label{abel}
  c=\sum_{j=1}^{p-1}(t_{j+1}-t_{j+2})\Theta_j\le\sum_{j=1}^{p-1}(t_{j+1}-t_{j+2})W_j=\sum_{s=2}^pt_sw_{s-1}.
\end{equation}

\subsection{The inequality}
If $p\le d=m+1$, then \eqref{abel} gives
\begin{equation}\label{smallp}
  c\le\kappa(1-t_1)\le\kappa\Bigl(1-\frac1p\Bigr).
\end{equation}
Let $p>d$ and $a=\sum_{s=2}^dt_s$. Then $a\le mt_1$ and $a+t_1\le1$, and \eqref{abel} gives
\begin{equation}\label{largep}
  c\le\kappa a+\frac\kappa2(1-t_1-a)=\frac\kappa2\bigl(1+a-t_1\bigr)\le\frac\kappa2\Bigl(1+\frac{m-1}{m+1}\Bigr)=\kappa\Bigl(1-\frac1d\Bigr),
\end{equation}
because
\begin{equation}\label{convex}
  a-t_1=\frac{m-1}{m+1}(a+t_1)+\frac2{m+1}(a-mt_1)\le\frac{m-1}{m+1}.
\end{equation}
This proves \eqref{main}, and $c=\kappa(1-\frac1q)$.

\subsection{The case of equality}
Let $x$ be a maximizer, normalized as in \S\ref{ssec:max}. Then equality holds in all the estimates above.

Suppose first that $p\le d$. Then $t_r=1/p$ for all $r$ by \eqref{smallp}, and $\sum_{s\ge2}\theta_s=\kappa(p-1)$. As $\theta_s\le\kappa$, we get $\theta_s=\kappa$ for $2\le s\le p$, so $u_2,\dots,u_p$ belong to the eigenspace $E$ of $R_u$ for the eigenvalue $\kappa=\rho_1$. By Proposition~\ref{prop:roots}(c), $x_1,\dots,x_p\in\R u\oplus E$ are tangent to a Helgason sphere.

Suppose next that $p>d$ and $m\ge2$. By \eqref{convex}, $a+t_1=1$ and $a=mt_1$. So $t_s=0$ for $s>d$ and $t_1=\dots=t_d=1/d$, and \eqref{abel} reads $\sum_{s=2}^d\theta_s=\kappa(d-1)$. We conclude as before.

Finally let $m=1$ and $p>d=2$. By \eqref{convex}, $t_2=a=t_1$. If $t_3=0$, then $\theta_2=\kappa$ by \eqref{abel}, and we conclude as before. We show that $t_3>0$ is impossible. Note that $W_j=(j+1)\frac\kappa2$, and that equality in \eqref{abel} means
\begin{equation}\label{tight}
  \Theta_j=W_j\qquad\text{whenever }t_{j+1}>t_{j+2}.
\end{equation}

\emph{Claim.} If $x$ is a maximizer, normalized as in \S\textup{\ref{ssec:max}}, and $t_3>0$, then equality holds in Proposition~\textup{\ref{prop:roots}(a)} for the vector $u$, and $\rho_1(R_u)\le\frac34\kappa$.

To prove the claim, let $k+1\ge3$ be the number of nonzero $t_r$. By \eqref{tight} with $j=k$,
\[
  W_k=\Theta_k\le\sum_{i=1}^k\rho_i(R_u)\le k\,\frac\kappa2+\sum_i\Bigl(\rho_i(R_u)-\frac\kappa2\Bigr)_+\le(k+1)\frac\kappa2=W_k ,
\]
which gives the first assertion. If $\rho_1(R_u)=\kappa$, then all other eigenvalues are at most $\kappa/4$ by Proposition~\ref{prop:roots}(c), and $\sum_{i\le k}\rho_i(R_u)\le\kappa+(k-1)\frac\kappa4<(k+1)\frac\kappa2$ because $k\ge2$. This is a contradiction, and the second assertion follows from Proposition~\ref{prop:roots}(d).

By the claim, $\theta_2\le\frac34\kappa<W_1$, so $t_2=t_3$ by \eqref{tight}. Let $l\ge3$ be the largest index with $t_l=t_1$, and let $V=\spn(x_1,\dots,x_l)$. Then \eqref{tight} holds for $j=l-1$. Let $P$ be the orthogonal projection of $\fp$ onto the orthogonal complement of $u$ in $V$, and let $Y=R_u-\frac\kappa2$. Then
\[
  \frac\kappa2=\Theta_{l-1}-(l-1)\frac\kappa2=\tr(PY)\le\tr(PY_+)\le\tr(Y_+)\le\frac\kappa2 ,
\]
where $Y_+$ is the positive part of $Y$. Hence $\tr((1-P)Y_+)=0$, that is, $\ran Y_+\subseteq V$. By Proposition~\ref{prop:roots}(d), after conjugation with an element of $K$ we have $u\in\fa$ and $\lambda(u)^2>\kappa/2$ for some long root $\lambda$. So $\fp_\lambda\subseteq\ran Y_+\subseteq V$. Choose a unit vector $y\in\fp_\lambda$. With $h=h_\lambda/\abs{h_\lambda}$ we have $\ip{R_yh}h=\abs{[y,h]}^2=\ip{R_hy}y=\lambda(h)^2=\kappa$, and therefore $\rho_1(R_y)=\kappa$.

On the other hand, choose an orthonormal basis $y=v_1,v_2,\dots,v_l$ of $V$. As $x_1,\dots,x_l$ are pairwise orthogonal vectors of the same length $t_1^{1/2}$ in $V$, the tuple $(t_1^{1/2}v_1,\dots,t_1^{1/2}v_l,x_{l+1},\dots,x_p)$ arises from $x$ by an element of $O(p)$. So it is a maximizer. It is normalized as in \S\ref{ssec:max} with the same numbers $t_r$, and its first vector is $t_1^{1/2}y$. The claim gives $\rho_1(R_y)\le\frac34\kappa$. This contradiction completes the proof of Theorem~\ref{thm:main}.\qed

\section{Matrix inequalities and Lie algebras}\label{sec:matrices}

\subsection{Classical matrix spaces}\label{ssec:table}
In a concrete case one only has to know $d$ and
\[
  \kappa=\max\{\lambda(h)^2:\ \lambda\in\Sigma,\ h\in\fa,\ \abs h=1\}.
\]
The values of $\kappa$ for all irreducible symmetric spaces, with the metric given by the Killing form, can be found in \cite{LiuX}.
For $X\in\F^{a\times b}$, $\F=\R,\C,\bH$, let $X^*$ be the conjugate transpose of $X$ and $\norm X^2=\sum_{i,j}\abs{X_{ij}}^2$. Table~\ref{tab} lists inequalities
\begin{equation}\label{Q}
  \sum_{r,s=1}^pQ(X_r,X_s)\le c\,\Bigl(\sum_{r=1}^p\norm{X_r}^2\Bigr)^2
\end{equation}
that follow from \eqref{alg}, where $Q$ is one of the expressions
\begin{align*}
  Q_1(X,Y)&=\norm{[X,Y]}^2,\\
  Q_2(X,Y)&=\norm{XY^*-YX^*}^2+\norm{X^*Y-Y^*X}^2,\\
  Q_3(X,Y)&=\norm{X\overline Y-Y\overline X}^2 .
\end{align*}
For matrices over the octonions $\bO$ the expression $Q_1$ has to be interpreted as explained below. The constant $c$ in the table is valid for all $p$ and optimal for $p\ge d$. For $2\le p<d$ the optimal constant is obtained by multiplying $c$ by $(1-\frac1p)/(1-\frac1d)$. In the last column, $SL(n,\bH)$ stands for $SU^*(2n)$, and $SU(n,\F)$ for $SO(n)$, $SU(n)$ and $Sp(n)$, respectively.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lllll@{}}
\toprule
matrices & $Q$ & $c$ & $d$ & symmetric space\\
\midrule
Hermitian over $\R,\C,\bH$, $n\ge2$ & $Q_1$ & $1,\ \frac43,\ \frac85$ & $2,3,5$ & $SL(n,\F)/SU(n,\F)$\\
Hermitian over $\bO$, $n=3$ & $Q_1$ & $\frac{16}9$ & $9$ & $E_6^{(-26)}/F_4$\\
real skew-symmetric, $n\ge4$ & $Q_1$ & $\frac23$ & $3$ & $SO(n)$\\
real skew-symmetric, $n=3$ & $Q_1$ & $\frac13$ & $3$ & $SO(3)$\\
skew-Hermitian over $\C$, $n\ge2$ & $Q_1$ & $\frac43$ & $3$ & $SU(n)$\\
skew-Hermitian over $\bH$, $n\ge1$ & $Q_1$ & $\frac83$ & $3$ & $Sp(n)$\\
rectangular over $\R$, $a,b\ge2$ & $Q_2$ & $2$ & $2$ & $SO(a,b)/S(O(a)\times O(b))$\\
rectangular over $\C$ & $Q_2$ & $4$ & $2$ & $SU(a,b)/S(U(a)\times U(b))$\\
rectangular over $\bH$ & $Q_2$ & $6$ & $4$ & $Sp(a,b)/Sp(a)\times Sp(b)$\\
complex symmetric & $Q_3$ & $2$ & $2$ & $Sp(n,\R)/U(n)$\\
complex skew-symmetric, $n\ge2$ & $Q_3$ & $1$ & $2$ & $SO^*(2n)/U(n)$\\
\bottomrule
\end{tabular}
\bigskip
\caption{Optimal constants in \eqref{Q} for $p\ge d$. The matrices are of size $n\times n$, and of size $a\times b$ in the rectangular case.}\label{tab}
\end{table}

\emph{Hermitian matrices.} Central elements do not contribute to commutators, so we may restrict to matrices with trace zero. These form the space $\fp$ for $SL(n,\F)/SU(n,\F)$. The real diagonal matrices $h$ of trace zero form a maximal abelian subspace $\fa$, and the restricted roots are $h_i-h_j$, with multiplicity $\dim_\R\F$. So $\kappa=\max(h_i-h_j)^2/\sum_kh_k^2=2$ and $d=1+\dim_\R\F$. This proves \eqref{herm}. For $\F=\R,\C,\bH$ a direct computation gives
\[
  \norm{[X,Y]}^2=4\ip{X^2}{Y^2}-4\norm{X\circ Y}^2,\qquad X\circ Y=\tfrac12(XY+YX).
\]
The right-hand side makes sense in every Euclidean Jordan algebra, and we take it as the definition of $Q_1(X,Y)$ for Hermitian matrices over $\bO$. It is then different from $\norm{XY-YX}^2$, for which the inequality fails already for $p=2$. For example, let the octonion units be multiplied according to $e_ie_j=e_k$ for $(i,j,k)=(1,2,3)$, $(1,4,5)$, $(1,7,6)$, $(2,4,6)$, $(2,5,7)$, $(3,4,7)$, $(3,6,5)$ and their cyclic permutations, and let
\[
  X=\begin{pmatrix}1&-e_3&-e_6\\e_3&-1&e_2\\e_6&-e_2&0\end{pmatrix},\qquad
  Y=\begin{pmatrix}0&-2-e_7&e_2+e_5\\-2+e_7&0&-e_1+e_6\\-e_2-e_5&e_1-e_6&0\end{pmatrix}.
\]
Then $\norm X^2=8$, $\norm Y^2=18$ and $\norm{XY-YX}^2=292>2\norm X^2\norm Y^2$. Let $L(X)$ be the operator $Z\mapsto X\circ Z$. The elements $x=2L(X)$, $X$ of trace zero, form the space $\fp$ for the symmetric pair whose Lie algebra is generated by these operators, and from $[[L(X),L(Y)],L(Z)]=L(X\circ(Y\circ Z)-Y\circ(X\circ Z))$ one sees that $\abs{[x,y]}^2=Q_1(X,Y)$ if the invariant inner product is normalized by $\abs x=\norm X$. For the Albert algebra of Hermitian $3\times3$ matrices over $\bO$ this space is $E_6^{(-26)}/F_4$, the restricted roots are again $h_i-h_j$, now with multiplicity $8$, and $\kappa=2$. So $c=2(1-\frac19)$.

\emph{Compact Lie algebras.} Let $\fg_0$ be a compact simple Lie algebra with an invariant inner product, and let $\abs{\tilde\alpha}$ be the length of its longest roots, that is, $\abs{\tilde\alpha}^2=\max\{\abs{[x,y]}^2:x,y\in\fg_0\text{ orthonormal}\}$. The corresponding compact group is a symmetric space with $\fu=\fg_0\oplus\fg_0$ and $\fp=\{(x,-x):x\in\fg_0\}$. Its restricted roots are the roots of $\fg_0$, each with multiplicity $2$, so $d=3$. The norm of $(x,-x)$ is $\sqrt2\,\abs x$, and the norm of $[(x,-x),(y,-y)]=([x,y],[x,y])$ is $\sqrt2\,\abs{[x,y]}$. Therefore $\kappa=\frac12\abs{\tilde\alpha}^2$, and \eqref{alg} becomes
\begin{equation}\label{liealg}
  \sum_{r,s=1}^p\abs{[x_r,x_s]}^2\le\abs{\tilde\alpha}^2\Bigl(1-\frac1{\min\{p,3\}}\Bigr)\Bigl(\sum_{r=1}^p\abs{x_r}^2\Bigr)^2\qquad(x_1,\dots,x_p\in\fg_0).
\end{equation}
With respect to $\norm\cdot$ one finds $\abs{\tilde\alpha}^2=1$ for $\mathfrak{so}(n)$, $n\ge4$, $\abs{\tilde\alpha}^2=\frac12$ for $\mathfrak{so}(3)$, $\abs{\tilde\alpha}^2=2$ for $\mathfrak{su}(n)$, and $\abs{\tilde\alpha}^2=4$ for $\mathfrak{sp}(n)$. The algebra $\mathfrak{so}(4)$ is the sum of two ideals to which \eqref{liealg} applies with the same constant, compare Remark~\ref{rem:red}.

\emph{Rectangular matrices.} For $X\in\F^{a\times b}$ let $\widehat X=\bigl(\begin{smallmatrix}0&X\\X^*&0\end{smallmatrix}\bigr)$. These matrices form the space $\fp$ for the group preserving a Hermitian form of signature $(a,b)$ on $\F^{a+b}$, and
\[
  \norm{[\widehat X,\widehat Y]}^2=Q_2(X,Y),\qquad \norm{\widehat X}^2=2\norm X^2 .
\]
A maximal abelian subspace consists of the $\widehat X$ with $X_{ii}=h_i\in\R$ and $X_{ij}=0$ for $i\ne j$. The restricted roots are $h_i\pm h_j$ with multiplicity $\dim_\R\F$, $2h_i$ with multiplicity $\dim_\R\F-1$, and $h_i$ with multiplicity $\abs{a-b}\dim_\R\F$. As $\norm{\widehat X}^2=2\sum h_i^2$, we get $\kappa=1$, $d=2$ for $\F=\R$ and $a,b\ge2$, and $\kappa=2$, $d=\dim_\R\F$ for $\F=\C,\bH$. The constant in \eqref{Q} is $c=4\kappa(1-\frac1d)$. For $\F=\R$ and $a=b=2$ the space is a product of two hyperbolic planes, and Remark~\ref{rem:red} applies. For $\F=\R$ and $a=1$ it is the hyperbolic space of dimension $b$, with $\kappa=\frac12$ and $d=b$, and \eqref{Q} holds with $c=2(1-1/\min\{p,b\})$.

\emph{Complex symmetric and skew-symmetric matrices.} If $X$ and $Y$ are both complex symmetric or both complex skew-symmetric, then $\norm{[\widehat X,\widehat Y]}^2=2Q_3(X,Y)$. The corresponding matrices $\widehat X$ form the space $\fp$ for $Sp(n,\R)/U(n)$ in the first case and for $SO^*(2n)/U(n)$ in the second. In the first case the long restricted roots are $2h_i$ with multiplicity one, where $X=\operatorname{diag}(h_i)$ and $\norm{\widehat X}^2=2\sum h_i^2$. So $\kappa=2$, $d=2$ and $c=\frac12\cdot4\cdot\kappa(1-\frac12)=2$. In the second case let $X$ be the direct sum of the blocks $\bigl(\begin{smallmatrix}0&h_i\\-h_i&0\end{smallmatrix}\bigr)$, and of a zero block if $n$ is odd. Then $\norm{\widehat X}^2=4\sum h_i^2$, and the long restricted roots are $2h_i$, again with multiplicity one. So $\kappa=1$, $d=2$ and $c=1$.

\subsection{Complex tuples}
Let $\fu$ be a compact Lie algebra with an invariant inner product, let $\fu_\C$ be its complexification, and put $\abs{x+iy}^2=\abs x^2+\abs y^2$ for $x,y\in\fu$. The next lemma reduces inequalities for elements of $\fu_\C$ to the real case with twice as many elements. For matrices this idea is due to Ge, Li and Zhou \cite{GLZ}.

\begin{lemma}\label{lem:complex}
Let $z_r=x_r+iy_r$ with $x_r,y_r\in\fu$ for $1\le r\le p$, and put $v_r=x_r$ and $v_{p+r}=y_r$. Then
\[
  \sum_{r,s=1}^p\abs{[z_r,z_s]}^2=\sum_{a,b=1}^{2p}\abs{[v_a,v_b]}^2-2\Bigl|\sum_{r=1}^p[x_r,y_r]\Bigr|^2 .
\]
\end{lemma}

\begin{proof}
We have $[z_r,z_s]=([x_r,x_s]-[y_r,y_s])+i([x_r,y_s]+[y_r,x_s])$. So the difference of the left-hand side and the first sum on the right is the sum over $r,s$ of
\[
  -2\ip{[x_r,x_s]}{[y_r,y_s]}+2\ip{[x_r,y_s]}{[y_r,x_s]} .
\]
By invariance and the Jacobi identity, $\ip{[a,b]}{[c,d]}+\ip{[b,c]}{[a,d]}+\ip{[c,a]}{[b,d]}=0$ for $a,b,c,d\in\fu$. With $(a,b,c,d)=(x_r,x_s,y_r,y_s)$ this shows that the displayed term equals $-2\ip{[x_r,y_r]}{[x_s,y_s]}$. Summation over $r$ and $s$ gives the claim.
\end{proof}

\begin{corollary}\label{cor:complex}
Let $\fu=\fk\oplus\fp$, $\kappa$ and $d$ be as in Theorem~\ref{thm:main}. Then
\[
  \sum_{r,s=1}^p\abs{[z_r,z_s]}^2\le\kappa\Bigl(1-\frac1{\min\{2p,d\}}\Bigr)\Bigl(\sum_{r=1}^p\abs{z_r}^2\Bigr)^2\qquad(z_1,\dots,z_p\in\fp\otimes\C),
\]
and the constant is optimal for $p\ge d$. In the same way, \eqref{liealg} holds for $x_1,\dots,x_p\in\fg_0\otimes\C$ with $\min\{2p,3\}$ in place of $\min\{p,3\}$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:complex} the left-hand side is at most $\sum_{a,b=1}^{2p}\abs{[v_a,v_b]}^2$, and Theorem~\ref{thm:main} applies to the vectors $v_1,\dots,v_{2p}\in\fp$. For $p\ge d$ the constant is attained by elements of $\fp$. The second statement follows in the same way from \eqref{liealg}.
\end{proof}

For $2\le p<d$ the constant is not optimal in general, and numerical experiments suggest that $\min\{2p,d\}$ can be replaced by $\min\{p,d\}$. For $p=2$ this would mean that the maximum of the complex sectional curvature of $M$ is equal to $\kappa$. For compact simple Lie groups this was proved by Fox, who asks whether it holds for all irreducible symmetric spaces of compact type \cite[\S5.4]{Fox}.

For $\fu=\mathfrak u(n)$, $n\ge2$, Corollary~\ref{cor:complex} gives the optimal constant $c=\frac43$ in \eqref{c} for arbitrary complex $n\times n$ matrices and $p\ge3$. The same constant is optimal for real matrices, because it is attained by an orthonormal basis of $\mathfrak{sl}(2,\R)$. For complex symmetric matrices one obtains $c=1$, and for quaternionic matrices, embedded into complex matrices of twice the size, $c=\frac83$. These constants were found in \cite{GLZ}.

\begin{proof}[Proof of Corollary~\ref{cor:lie}]
Let $\fg_0$ be the compact real form fixed by $\tau$, with the inner product $-B$. Then $\norm{x+iy}^2=-B(x,x)-B(y,y)$ for $x,y\in\fg_0$. The squared length of the longest roots with respect to $-B$ is $\abs{\tilde\alpha}^2=1/h^\vee$, see \cite[(2.8)]{Fox}. So Corollary~\ref{cor:complex} gives the inequality with the constant $\frac23\cdot\frac1{h^\vee}$. By Theorem~\ref{thm:main} the constant is attained by three elements of $\fg_0$, for instance by an orthonormal basis of a subalgebra $\mathfrak{su}(2)$ belonging to a long root.
\end{proof}

More generally, let $\pi\colon\fg\to\mathfrak{gl}(V)$ be a nonzero representation that is unitary for the compact real form, and let $\ell$ be its Dynkin index, normalized to be $1$ for the representation of $\mathfrak{sl}(n,\C)$ on $\C^n$. Then $\abs{\tilde\alpha}^2=2/\ell$ for the Frobenius norm on $\pi(\fg)$, see \cite[Theorem~1.3]{Fox}, and for $p\ge3$ the optimal constant in \eqref{c} for matrices in $\pi(\fg)$ is $\frac4{3\ell}$. For the nontrivial representations of smallest dimension $26$, $27$, $56$ and $248$ of $F_4$, $E_6$, $E_7$ and $E_8$ the index is $6$, $6$, $12$ and $60$, and the constants are $\frac29$, $\frac29$, $\frac19$ and $\frac1{45}$.

\subsection{Submanifolds of space forms}

\begin{proof}[Proof of Corollary~\ref{cor:sub}]
Let $e_1,\dots,e_n$ and $\nu_1,\dots,\nu_b$ be orthonormal bases of the tangent space and of the normal space of $N$ at the point. Put $h_{ij}=h(e_i,e_j)$ and $h^\alpha_{ij}=\ip{h_{ij}}{\nu_\alpha}$, and let $X_i$ be the $n\times b$ matrix with the entries $(X_i)_{j\alpha}=h^\alpha_{ij}$, so that $h_{i1},\dots,h_{in}$ are the rows of $X_i$. By the equations of Gauss and Ricci,
\begin{align*}
  (X_iX_k^T-X_kX_i^T)_{jl}&=\ip{h_{ij}}{h_{kl}}-\ip{h_{kj}}{h_{il}}=\ip{\widehat R(e_i,e_k)e_l}{e_j},\\
  (X_i^TX_k-X_k^TX_i)_{\alpha\beta}&=\sum_j\bigl(h^\alpha_{ij}h^\beta_{kj}-h^\alpha_{kj}h^\beta_{ij}\bigr)=\pm\ip{R^\perp(e_i,e_k)\nu_\alpha}{\nu_\beta}.
\end{align*}
Hence $\abs{\widehat R}^2+\abs{R^\perp}^2=\sum_{i,k}Q_2(X_i,X_k)$ and $\abs h^2=\sum_i\norm{X_i}^2$. For $n,b\ge2$ the inequality is therefore the case of real rectangular matrices in Table~\ref{tab}. For $n=1$ its left-hand side is zero. For $b=1$ we have $R^\perp=0$ and $Q_2(X_i,X_k)=2(\norm{X_i}^2\norm{X_k}^2-\ip{X_i}{X_k}^2)$, so $\abs{\widehat R}^2\le2(1-\frac1n)\abs h^4$ as in \eqref{trivial}.

Let equality hold and $h\ne0$. Then $n,b\ge2$. A change of the basis $e_1,\dots,e_n$ acts on the tuple $(X_1,\dots,X_n)$ by an element of $O(n)$, and in addition it multiplies all $X_i$ from the left by an orthogonal matrix, which is the action of an element of $K$. So by Theorem~\ref{thm:main}, and by Remark~\ref{rem:red} if $n=b=2$, we can choose the basis such that $X_i=0$ for $i\ge3$, while $X_1$ and $X_2$ are orthogonal, have the same length and span a plane of curvature $\kappa=1$, that is, $Q_2(X_1,X_2)=\norm{\widehat X_1}^2\norm{\widehat X_2}^2=4\norm{X_1}^2\norm{X_2}^2$. By the proof of Proposition~\ref{prop:roots}(c), applied to one of the two factors if $n=b=2$, $\widehat X_1$ and $\widehat X_2$ are conjugate under $K$ to multiples of elements of $\fa$ that are dual to long roots, and the description of the roots in \S\ref{ssec:table} shows that such elements have exactly two nonzero coordinates, which are equal up to sign. So $X_1$ and $X_2$ have exactly two nonzero singular values, and these are equal. The rows of $X_1$ are $h_{11},h_{12},0,\dots,0$ and those of $X_2$ are $h_{12},h_{22},0,\dots,0$. Hence $h_{11}\perp h_{12}$, $h_{12}\perp h_{22}$ and $\abs{h_{11}}=\abs{h_{12}}=\abs{h_{22}}=:\mu>0$. With $\sigma=\ip{h_{11}}{h_{22}}$ we get
\[
  Q_2(X_1,X_2)=2(\sigma-\mu^2)^2+2\abs{h_{11}-h_{22}}^2\abs{h_{12}}^2=2(\mu^2-\sigma)^2+4\mu^2(\mu^2-\sigma).
\]
This is equal to $4(2\mu^2)^2=16\mu^4$ only if $\sigma=-\mu^2$, that is, $h_{22}=-h_{11}$. So $h$ has the asserted form with $\nu_1=h_{11}/\mu$ and $\nu_2=h_{12}/\mu$. Conversely, if $h$ has this form, then the same formula gives $Q_2(X_1,X_2)=16\mu^4$, and both sides of the inequality are equal to $32\mu^4$.
\end{proof}

\begin{remark}\label{rem:simons}
Let $A_1,\dots,A_b$ be the shape operators with respect to $\nu_1,\dots,\nu_b$. Expanding the squares one finds
\[
  \tfrac12\bigl(\abs{\widehat R}^2+\abs{R^\perp}^2\bigr)=\sum_{\alpha,\beta}\ip{A_\alpha}{A_\beta}^2+\sum_{\alpha,\beta}\norm{[A_\alpha,A_\beta]}^2-\Bigl\|\sum_\alpha A_\alpha^2\Bigr\|^2 .
\]
So Corollary~\ref{cor:sub} is equivalent to the inequality
\begin{equation}\label{shape}
  \sum_{\alpha,\beta}\ip{A_\alpha}{A_\beta}^2+\sum_{\alpha,\beta}\norm{[A_\alpha,A_\beta]}^2\le\Bigl(\sum_\alpha\norm{A_\alpha}^2\Bigr)^2+\Bigl\|\sum_\alpha A_\alpha^2\Bigr\|^2
\end{equation}
for real symmetric matrices. For comparison, Li and Li \cite{LL} proved that the left-hand side is at most $\frac32(\sum_\alpha\norm{A_\alpha}^2)^2$. Quartic forms of this kind are also studied in a preprint of Ge and Jia that is cited in \cite{GJL} and that was not available to us. This sum appears in Simons' formula \cite{Si}: if $N$ is an $n$-dimensional minimal submanifold of a unit sphere and $S=\abs h^2$, then
\[
  \tfrac12\Delta S=\abs{\nabla h}^2+nS-\sum_{\alpha,\beta}\ip{A_\alpha}{A_\beta}^2-\sum_{\alpha,\beta}\norm{[A_\alpha,A_\beta]}^2 .
\]
Here $\sum_\alpha A_\alpha^2=(n-1)g-\Ric$, and for closed $N$ integration of \eqref{shape} gives
\[
  \int_N\bigl(S^2+\abs{\Ric-(n-1)g}^2-nS\bigr)\ge\int_N\abs{\nabla h}^2 .
\]
For $n=2$ this is the inequality $\int_NS(3S-4)\ge2\int_N\abs{\nabla h}^2$, which also follows from \cite{LL} and in which the Veronese surface attains equality. For $n\ge3$ the optimal lower bound $\max S\ge n$ for closed minimal submanifolds that are not totally geodesic was recently proved by Ge, Jia and Li \cite{GJL}.
\end{remark}

\section{Harmonic maps}\label{sec:harmonic}

\begin{proof}[Proof of Theorem~\ref{thm:harmonic}]
Let $n=\dim X$ and let $e_1,\dots,e_n$ be a local orthonormal frame. The Bochner formula of Eells and Sampson \cite{ES}, see also \cite{EL}, reads for the harmonic map $f$
\[
  \tfrac12\Delta\abs{df}^2=\abs{\nabla df}^2+\sum_i\ip{df(\Ric e_i)}{df(e_i)}-\sum_{i,j}\ip{R(df(e_i),df(e_j))df(e_j)}{df(e_i)} .
\]
The second term on the right is at least $\varrho\abs{df}^2$. By Theorem~\ref{thm:main} the last sum is at most $\kappa(1-\frac1q)\abs{df}^4$. Hence, by \eqref{gap},
\begin{equation}\label{bochner}
  \tfrac12\Delta\abs{df}^2\ge\abs{\nabla df}^2+\abs{df}^2\Bigl(\varrho-\kappa\,\frac{q-1}q\,\abs{df}^2\Bigr)\ge0 .
\end{equation}
Since $X$ is closed, the integral of the left-hand side vanishes, and equality holds in both inequalities. So $\nabla df=0$. Then $f$ is totally geodesic and $\abs{df}^2$ is constant. If $f$ is not constant, then $\abs{df}^2=\frac q{q-1}\cdot\frac\varrho\kappa$, and at every point equality holds in \eqref{main} for $x_i=df(e_i)$. By the equality statement in Theorem~\ref{thm:main} we can choose the $e_i$ at a given point such that $df(e_i)=0$ for $i>q$, while $df(e_1),\dots,df(e_q)$ are orthogonal, of length $\sigma$ with $\sigma^2=\varrho/((q-1)\kappa)$, and tangent to a Helgason sphere.

Let $H$ be the orthogonal complement of $\ker df$ in $TX$. It has rank $q$, and $df$ restricted to $H$ is $\sigma$ times an isometry. As $\nabla df=0$, the bundles $\ker df$ and $H$ are parallel. By de Rham's theorem the universal covering $\widetilde X$ is a Riemannian product $S\times X'$ with $TS=H$, and the lift $\tilde f$ of $f$ is constant on the factors $\{s\}\times X'$. The restriction of $\tilde f$ to $S\times\{x'\}$ is totally geodesic and multiplies the metric by $\sigma^2$. Its image is a complete totally geodesic submanifold of dimension $q$, and at one point its tangent space is contained in the tangent space of a Helgason sphere. So it is a totally geodesic submanifold of this Helgason sphere, and it has constant curvature $\kappa$. Hence $S$ is complete, simply connected and of constant curvature $\sigma^2\kappa=\varrho/(q-1)$, that is, a round sphere.
\end{proof}

The theorem is sharp if $\dim X\ne d+1$: the round $q$-sphere $S$ of curvature $\varrho/(q-1)$ has a homothetic immersion onto a totally geodesic $q$-dimensional submanifold of a Helgason sphere, and this map satisfies the assumptions with equality in \eqref{gap}. If $\dim X\ge d+2$, one composes it with the projection $S\times X'\to S$, where $X'$ is a closed manifold of dimension $\dim X-d$ with $\Ric\ge\varrho g$. If $\dim X=d+1$, then equality is impossible, because $X'$ would be one-dimensional, in contradiction to $\Ric\ge\varrho g$. In this case we do not know the best constant.

\section{Remarks}

\begin{remark}\label{rem:red}
Let $M$ be a symmetric space whose universal covering is a product of irreducible symmetric spaces $M_1,\dots,M_l$ of compact type, with constants $\kappa_i$ and $d_i$, and a Euclidean space. The left-hand side of \eqref{main} is the sum of the corresponding expressions for the factors, and $\sum_ia_i^2\le(\sum_ia_i)^2$ for $a_i\ge0$. So \eqref{main} holds with the constant $\max_i\kappa_i(1-1/\min\{p,d_i\})$, and this is optimal. If the $x_r$ are not all zero, then equality forces all of them to be tangent to one of the factors $M_i$, and Theorem~\ref{thm:main} describes the equality case there.
\end{remark}

\begin{remark}
Theorem~\ref{thm:main} can be stated without reference to a tuple. Let $p\ge2$. For a symmetric bilinear form $h$ on $T_oM$ let $(\mathring Rh)(x,y)=\sum_ih(R(e_i,x)y,e_i)$, where $e_1,e_2,\dots$ is an orthonormal basis. On trace-free forms $-\mathring R$ is the curvature operator of the second kind, in the normalization of \cite{LP}. If $h=\sum_r\ip{x_r}\cdot\ip{x_r}\cdot$, then $\tr h=\sum_r\abs{x_r}^2$, and $\ip{\mathring Rh}h$ is the left-hand side of \eqref{main}. So the theorem says that
\[
  \ip{\mathring Rh}h\le\kappa\Bigl(1-\frac1{\min\{p,d\}}\Bigr)(\tr h)^2
\]
for every positive semidefinite $h$ of rank at most $p$, and that for $h\ne0$ equality holds if and only if $h$ is a multiple of the metric on a subspace of dimension $\min\{p,d\}$ that is tangent to a Helgason sphere, extended by zero to the orthogonal complement.
\end{remark}

\begin{remark}
For $SL(n,\R)/SO(n)$, Theorem~\ref{thm:main} is the DDVV inequality with its equality case, first proved in \cite{Lu,GT}. Up to an orthogonal change of the tuple only two of the matrices are nonzero, and up to conjugation by an orthogonal matrix they are $\mu\operatorname{diag}(1,-1,0,\dots,0)$ and $\mu(E_{12}+E_{21})$ with $\mu>0$.
\end{remark}

\begin{remark}
Theorem~\ref{thm:ricci} concerns the operators $x\mapsto R_x$ for $x\in\fp$, or, in the case of groups, the operators $-\ad(x)^2$ for $x$ in a compact Lie algebra $\fg_0$. Fox \cite[Remark~5.5]{Fox} asks for an analogous estimate of the eigenvalues of $\ad(x)^*\ad(x)$ for arbitrary $x\in\fg_0\otimes\C$. For $\fg_0=\mathfrak{su}(n)$ this is the conjecture of Lu and Wenzel, for which a proof was recently posted by Tang \cite{Tang}; for the orthogonal algebras see \cite[Theorem~5.1]{Zh}. Both papers are preprints that have not been refereed.
\end{remark}

\end{document}